\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,top=23mm,bottom=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Nonunimodal Bruhat intervals in universal Coxeter groups},pdfauthor={Yuxin Hou},
 pdfkeywords={Bruhat order, universal Coxeter groups, rank numbers, unimodality}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\subw}{\preceq}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\del}{\Delta}
\newcommand{\Prob}{\mathbb{P}}
\title{\vspace{-2.5em}\bfseries Nonunimodal Bruhat intervals in\\universal Coxeter groups}
\author{Yuxin Hou}
\date{}
\begin{document}
\maketitle
\vspace{-2.4em}
\begin{abstract}
We construct intervals in the strong Bruhat order on the universal Coxeter group of rank three whose rank sequences are not unimodal. An interval with endpoint lengths $196$ and $210$ has consecutive rank numbers $676,675,676$. For every fixed rank difference $d\ge 12$, the depth of a strict valley at rank four is unbounded. More generally, given $k\ge 1$ and $d\ge 14k+37$, we can prescribe the rank numbers at ranks $3$ through $2k+5$ up to any sufficiently large common integer translation. The rank numbers increase strictly before this range and decrease strictly after it. The construction uses a recurrence for distinct subwords in which repeating a block adds a fixed polynomial.
\end{abstract}

\section{Rank numbers of intervals}

Let $U_r$ be the free product of $r$ groups of order two. For an interval
$[u,v]$ in the strong Bruhat order, write $|w|$ for Coxeter length and put
\[
 B_{u,v}(t)=\sum_{u\le w\le v} t^{|w|-|u|}=\sum_{i=0}^d a_i t^i,
 \qquad d=|v|-|u|.
\]
A unimodal sequence may have a plateau, but cannot have a strict valley
$a_{i-1}>a_i<a_{i+1}$. Here is an example in
$U_3=\langle a,b,c\mid a^2=b^2=c^2=1\rangle$.
Let $H_j$ be the alternating word of length $j$ on $a,b$ starting with $a$,
and set $P_j=H_jc$. For
\begin{equation}\label{ex}
 u=P_{13}^{13}P_8P_4,\qquad v=P_{13}u,
\end{equation}
the rank sequence is
\[
 (1,199,537,676,675,676,663,617,536,433,324,222,120,34,1).
\]
We compute these numbers in Section~\ref{sec:valley}. The same construction
allows the depth of the valley to grow while $d$ stays fixed.

\begin{theorem}\label{th:valley}
For any integers $d\ge12$ and $N\ge1$, there is an interval of rank
difference $d$ in $U_3$ with $\min(a_3,a_5)-a_4\ge N$.
\end{theorem}

\begin{theorem}\label{th:height}
Fix integers $k\ge1$, $d\ge14k+37$ and $h_3,\ldots,h_{2k+5}$.
For every sufficiently large integer $T$ there is an interval of rank
difference $d$ in $U_3$ with
\[
 a_i=T+h_i\quad(3\le i\le 2k+5),\qquad
 a_0<a_1<a_2<a_3,\qquad a_{2k+5}>a_{2k+6}>\cdots>a_d.
\]
\end{theorem}

Taking $h_i=1$ for even $i$ and $h_i=0$ for odd $i$ gives exactly $k+1$
interior peaks of height $T+1$ and $k$ interior valleys of height $T$.
The two endpoints in both theorems differ only by prepending one block $P_{d-1}$.

For principal intervals in crystallographic Coxeter groups,
Bj\"orner and Ekedahl~\cite[Theorem A]{BE} proved $a_i\le a_j$ for
$i<j\le d-i$. Our lower endpoints are nonidentity elements.
Brenti's conjecture for Weyl groups concerns rank log-concavity
\cite[Conjecture 2.11]{Brenti}. Tang~\cite{Tang} gave a counterexample in a
symmetric group. Failure of log-concavity alone does not rule out
unimodality. Graham~\cite{Graham} used intervals in $U_3$ to compare
coefficients of the $cd$-index.

\newpage
\section{Counting distinct words}\label{sec:count}
Every element of $U_r$ has a unique reduced word: consecutive letters
are distinct, and there are no braid moves between distinct generators.
By the word and subword properties~\cite[Theorems 3.3.1 and 2.2.2]{BB},
$u\le v$ means that $u$ occurs in $v$ as a subsequence, denoted $u\subw v$.
We count a word once, however many embeddings it has.

Put $q=1+t$, $I_0=1$ and $I_j=q(1+t+\cdots+t^{j-1})$ for $j\ge1$.
Every interval of rank difference $j$ on two generators has polynomial $I_j$:
both alternating words of any strictly intermediate length contain the
lower word and occur in the upper word. Thus all intervals in $U_2$ are
unimodal, as are those in $U_1$. Since no subword can introduce a new
letter, \eqref{ex} is an interval with the same ranks in every $U_r$ with
$r\ge3$. Three generators are therefore necessary and sufficient.

Let $W$ be the empty word $\eps$ or a reduced word starting in $a$ or $b$.
For $p\ge1$ put
\[
 R_p(W)=B_{W,P_pW}(t)-1-t,\qquad R_p(\eps)=q(I_p-1).
\]
The second identity follows by appending $c$ or not to each subword of
$H_p$. The only word in $[W,P_pW]$ starting in $c$ is $cW$: the initial
$c$ cannot match any part of $W$, and at most $|W|$ letters remain after
it in the upper word. Consequently $1+R_p(W)$ counts the words that do
not start in $c$.

\begin{lemma}\label{lem:block}
For $p\ge s\ge1$ we have
\begin{align}
 R_p(P_sW)&=I_{p-s}R_s(W)+K_{p,s},\label{rec}\\
 K_{p,s}&=I_{2\lfloor p/2\rfloor}-1-t
       +tq\sum_{h=0}^{s-1}I_h-\ind_{\{p=s\}}t^2 I_{s-1}.\label{K}
\end{align}
\end{lemma}
\begin{proof}
Take a word in $[P_sW,P_pP_sW]$ not starting in $c$. Cut it just after
its shortest prefix containing $H_sc$ as a subsequence. The suffix
contains $W$, since the cut is as early as possible. Embed this prefix
greedily from the left in $H_pcH_scW$. Its final $c$ must use one of the
two displayed occurrences of $c$; otherwise there is no room for $W$.

If it uses the first, the prefix is $Ec$ with $H_s\subw E\subw H_p$.
Conversely every such $E$ gives a prefix whose final letter is the
first possible completion of $H_sc$.
The suffix can be any word of $[W,P_sW]$ not starting in $c$. This gives
$I_{p-s}(1+R_s(W))$.

If it uses the second, the suffix is exactly $W$. A prefix with just
one $c$ is now $Ec$ with $H_s\subw E\subw H_pH_s$ and $E\not\subw H_p$.
In the concatenation $H_pH_s$ we may keep just one copy of a doubled
letter at the join, since $E$ alternates. This leaves $H_{2\lfloor p/2\rfloor+s}$
and gives $I_{2\lfloor p/2\rfloor}-I_{p-s}$.

The remaining prefix has the form $CcDc$, with nonempty $C\subw H_p$
and $D\subw H_s$. Let $h$ be the length of the longest prefix of $H_s$
contained in $C$. Then $h<s$, and $D$ must contain the last $s-h$
letters of $H_s$. Indeed, using fewer than $h$ letters of $C$ would only
require a longer suffix of $H_s$ in $D$. Conversely the longest match
in $C$ followed by these last $s-h$ letters in $D$ matches $H_s$.
The next $c$ then completes $H_sc$, since the first $c$ came too early.
Thus the possible $D$ have polynomial $I_h$ relative to that suffix.

If $C$ starts in $a$,
then $C=H_h$ with $h>0$. If it starts in $b$, its first letter cannot
help match $H_s$, so $|C|=h+1$ with
$h+2\le p$, since an alternating word starting in $b$ skips the first
letter of $H_p$. The excess length $|C|+|D|+1-s$ gives $tI_h$ and $t^2 I_h$,
respectively. Summing gives $tq\sum_{h=0}^{s-1} I_h$ less $tI_0$ and, when
$p=s$, $t^2I_{s-1}$. Each choice reconstructs a reduced word with the
specified cut and earliest placement. The sum of the contributions is
$1+R_p(P_sW)$, which proves \eqref{rec}.
\end{proof}

\newpage
\section{A strict valley at rank four}\label{sec:valley}

Let $p\ge11$, $z\ge0$ and take $u=P_p^zP_8V$, $v=P_pu$, where $V$
is empty or starts in $a$ or $b$. Since $I_0=1$, each repetition of
$P_p$ adds the same polynomial:
\begin{equation}\label{base}
 B_{u,v}=1+t+zK_{p,p}+K_{p,8}+I_{p-8}R_8(V).
\end{equation}
For $s\in\{8,p\}$ and $r=3,4,5$, equation~\eqref{K} gives
\begin{equation}\label{coef}
 [t^r]K_{p,s}=4(s-r+1)+2\ind_{\{p>s\}}.
\end{equation}
Indeed $[t^i]\sum_{h=0}^{s-1}I_h=2(s-i)-1$ for $1\le i<s$.
The two terms from $tq$ thus give $4(s-r+1)$, and the coefficient $2$
from $I_{2\lfloor p/2\rfloor}$ is cancelled only when $p=s$.

Write $f_i=[t^i]qR_8(V)$, with $f_i=0$ for $i\le0$. The two polynomials
$K_{p,p}$ and $K_{p,8}$ each have successive differences $-4$ here.
Since $(1-t)I_{p-8}=q(1-t^{p-8})$, we obtain
\begin{equation}\label{diff}
 a_j-a_{j-1}=-4(z+1)+f_j-f_{j-(p-8)}\qquad (j=4,5).
\end{equation}

\paragraph{The example.}
For $V=P_4$ we get
$R_8(P_4)=K_{8,4}+I_4q(I_4-1)$, whose first five coefficients
starting in degree one are $(7,19,26,29,28)$. Thus $f_4=55$ and $f_5=57$.
For $p\ge13$ the shifted terms vanish. Choosing $z=13$ puts
$4(z+1)=56$ strictly between $55$ and $57$, so the differences are
$-1$ and $1$. At $p=13$ the endpoints have lengths $196$ and $210$.
Expanding \eqref{base} gives the sequence in Section~1; in particular
\[
 (a_3,a_4,a_5)=(104,155,208)+13(44,40,36)=(676,675,676).
\]

\begin{proof}[Proof of Theorem~\ref{th:valley}]
Set $p=d-1$ and $V_m=P_6P_4P_2^{4+m}$ for an integer $m\ge0$.
First take $m=0$. Applying \eqref{rec} from the right gives
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
 & $[t]$ & $[t^2]$ & $[t^3]$ & $[t^4]$ & $[t^5]$\\
\midrule
$R_2(\eps)$ &2&3&1&0&0\\
$R_2(P_2^3)$ &11&12&1&0&0\\
$R_4(P_2^4)$ &14&39&39&15&1\\
$R_6(P_4P_2^4)$ &19&78&141&138&73\\
$R_8(V_0)$ &26&133&334&512&500\\
\bottomrule
\end{tabular}
\end{center}
Each extra $P_2$ contributes $K_{2,2}=3tq$, multiplied by $I_2=q^2$
at each of the three steps from $2$ to $8$. Thus
$qR_8(V_m)=qR_8(V_0)+3mtq^8$, so
\[
 (f_1,\ldots,f_5)=(26,159,467,846,1012)+3m(1,8,28,56,70).
\]
As $p-8\ge3$, the shift in \eqref{diff} subtracts a nonnegative term at
$j=4$ and at most $f_2$ at $j=5$. We need $4(z+1)$ between
$f_4=846+168m$ and $f_5-f_2=853+186m$. Taking $z=211+44m$ yields
\[
 a_3-a_4\ge 2+8m,\qquad a_5-a_4\ge 5+10m .
\]
Both differences tend to infinity with $m$, while $|v|-|u|=d$.
\end{proof}

\paragraph{An independent check of \eqref{ex}.}
At each length, group the words by the end position of their
leftmost embedding in $v$, the length of the longest prefix of $u$ they
contain, and their last letter. Start with the empty word. Extend by
each different letter at its first available position in $v$, advancing
the prefix of $u$ whenever its next letter matches. Each word has exactly
one path. At length $|u|+i$, the sum of the counts with the whole of $u$
matched is $a_i$. Such words can still be extended.

\newpage
\section{Prescribing rank numbers}\label{sec:linear}

To prescribe several ranks, we use many different blocks. Fix $k,d$ as
in Theorem~\ref{th:height} and write
\[
 L=2k+4,\qquad M=6L+6,\qquad n=d-1,\qquad \lambda=n-M\ge L+2.
\]
Take the upper word to be $P_nP_{n-1}\cdots P_\lambda$ and delete its first
block to get the lower word. Write $B_0$ for the resulting rank polynomial.
Now repeat each block of length $n-m+1$ an additional $z_m$ times in the
upper word, and again delete just its first block for the lower word.
In \eqref{rec} each unit drop multiplies the rest of the count by $I_1=q$,
whereas repetitions contribute $I_0=1$. Thus Lemma~\ref{lem:block} gives
\begin{equation}\label{linear}
 B_{u,v}=B_0+C_z,\qquad
 C_z=\sum_{m=0}^M z_m q^m F_{n-m},\qquad F_p=K_{p,p}.
\end{equation}
We first use signed integers $z_m$ to get the desired rank numbers.
We then make the multiplicities nonnegative by adding a positive vector
whose contribution is constant on ranks $3,\ldots,L+1$.

For a polynomial $C$ put $\del_j C=[t^{j+1}]C-[t^j]C$ and
$D_z=(1-t)C_z/t$. As $C_z$ has zero constant coefficient,
$[t^j]D_z=\del_j C_z$ for $j\ge0$. For $p\ge\lambda$, \eqref{K} gives
\begin{equation}\label{A}
 (1-t)F_p/t\equiv A_p(t):=(p+1)+(2p-3)t+(p-6)t^2-\frac{4t^3}{1-t}
 \pmod{t^{L+1}}.
\end{equation}
Indeed, the first three nonzero coefficients of $F_p$ are
$p+1,3p-2,4p-8$. The formula $[t^r]F_p=4(p-r+1)$ holds for
$3\le r\le p-2$ and also at $p-1$ for even $p$. This covers $r=L+1$
since $L+2$ is even.

\begin{lemma}\label{lem:integer}
The map $z\mapsto(\del_j C_z)_{0\le j\le L}$ from $\mathbb Z^{M+1}$
to $\mathbb Z^{L+1}$ is onto.
\end{lemma}
\begin{proof}
Write $f=\sum_m z_m q^m$. Since $A_{n-m}=A_n-mq^2$, \eqref{A} gives
\[
 D_z\equiv\mathcal Df:=A_n f-q^3 f'\pmod{t^{L+1}}.
\]
Every integral polynomial in $t$ of degree at most $L+1$ can be used as
$f$: expand it in powers of $q=1+t$ and use $L+1\le M$. It suffices to prove surjectivity modulo every
prime $\ell$: any nonzero finitely generated abelian cokernel would have
a quotient of prime order.

Work over $\mathbb F_\ell$ and put $y=t/q$, so $dy/dt=q^{-2}$.
The identity
\[
 \frac{A_n}{q^3}=\frac{n-3}{q}-\frac{t}{1-t^2}+\frac4{q^2}
       =\frac{\phi'}{\phi}+\frac{c}{q^2}
\]
holds with
\[
 (\phi,c)=
 \begin{cases}
 (q^{n-3}(1-t^2)^{(\ell+1)/2},4),& \ell\ne2,\\
 (q^n,1),& \ell=2 .
 \end{cases}
\]
In either case $c\ne0$, $\phi(0)=1$ and
$\mathcal D(\phi G(y))=q\phi(cG(y)-G'(y))$.
Given the target series, divide by $q\phi$, substitute $t=y/(1-y)$
and truncate at degree $L$. On polynomials of degree at most $L$ the
operator $c-\partial_y$ is invertible, since differentiation is nilpotent.
Solve for $G$ there and truncate $\phi G(t/q)$ at degree $L+1$ in $t$.
Differentiation loses at most one order, so the result gives the required
coefficients through degree $L$.
\end{proof}

\newpage
\section{A positive vector with a flat interval of ranks}\label{sec:flat}

\begin{lemma}\label{lem:flat}
There is a vector $g\in\mathbb Z_{>0}^{M+1}$ such that
\[
 \del_j C_g>0\ (0\le j<3),\qquad
 \del_j C_g=0\ (3\le j\le L),\qquad
 \del_j C_g<0\ (L<j\le n).
\]
\end{lemma}
\begin{proof}
We construct a rational vector first. Replace $(1-t)F_p/t$ by $A_p$
in $D_z$, and denote the resulting series by $\widetilde D_z$.
In the variable $q=1+t$, direct multiplication gives
\begin{equation}\label{Q}
 (1-t)\widetilde D_z=Q_z(1+t),\quad
 Q_z(q)=\sum_{m=0}^M z_m q^{m+1}
 \big(8+(2p-9)q+(2-p)q^2\big),\quad p=n-m .
\end{equation}
Here $Q_z$ is a polynomial, so we may evaluate it at $q=2$.

\smallskip\noindent\emph{A preliminary vector.}
Set $z_{M+1}=0$ and $z_M=1$. For $m=M+1,M,\ldots,3$ solve
\[
 8z_m+(2p-7)z_{m-1}-p z_{m-2}=0,\qquad p=n-m.
\]
This sets $[q^{m+1}]Q_z=0$ and gives $z_1,\ldots,z_M>0$.
Taking $z_0=(4n-14)z_1+16z_2$ yields
\[
 Q_z(q)=R(q)-(\lambda-2)q^{M+3},\qquad \deg R\le3,\quad R(2)=0,
\]
since $R(2)=-4z_0+(16n-56)z_1+64z_2$. Dividing $R$ by $2-q$
leaves a polynomial of degree at most two. Thus for every $j\ge3$,
\begin{equation}\label{model}
 [t^j]\widetilde D_z=-(\lambda-2)\sum_{i=0}^j\binom{M+3}{i}.
\end{equation}

\smallskip\noindent\emph{Cancelling the prescribed differences.}
Put $V(t)=(\lambda-2)\sum_{j=3}^L\big(\sum_{i=0}^j\binom{M+3}{i}\big)t^j$
and $H(q)=(2-q)V(q-1)$.
Choose $e$ supported on $0,\ldots,L-2$ by matching $Q_e$ to $H$ in
degrees $L+1,L,\ldots,4$. This determines $e_{L-2},\ldots,e_1$ in that
order, since the coefficient of $e_m$ in degree $m+3$ is $-(n-m-2)$.
Set $e_0=-\sum_{m\ge1}2^me_m$. Then $Q_e(2)=0$ because each basis
polynomial in \eqref{Q} takes the value $-4\cdot2^m$ at $2$.
Hence $(Q_e-H)/(2-q)$ is a polynomial of degree at most two.
For $c=z+e$, the coefficients of $\widetilde D_c$ vanish in degrees
$3,\ldots,L$ and still satisfy \eqref{model} for $j>L$.

\smallskip\noindent\emph{Positivity.}
For $w_m=2^m z_m$ the backward rule becomes
\[
 w_{m-2}=\left(1-\frac{7}{2p}\right)w_{m-1}+\frac2p w_m .
\]
The coefficients are positive with sum $1-3/(2p)$, between
$(1-1/p)^2$ and $1$. As $w_M=2^M$ and $w_{M-1}\ge 2^M/2$,
successive minima of adjacent pairs give, for $1\le j\le M$,
\begin{equation}\label{bounds}
 2^M\ge w_j\ge \frac{2^M}{2}
 \prod_{p=\lambda}^{n-3}(1-1/p)^2
 =\frac{2^M}{2}\left(\frac{\lambda-1}{n-3}\right)^2
 >\frac{2^M}{98}.
\end{equation}
The last inequality uses $M=6L+6$ and $\lambda\ge L+2$.
The lower bound follows by multiplying the factors: each step retains
at least $(1-1/p)^2$ times the smaller of the previous two values.

\newpage
Write $B=\sum_{i=0}^L\binom{M+3}{i}$. By evaluating $(1+x)^{M+3}$
at $x=1/6$ we obtain
\[
 B\le6^L(7/6)^{6L+9}<\tfrac92\,16^L.
\]
For $H(q)=\sum h_iq^i$ this gives
$\sum_i 2^i|h_i|\le4(\lambda-2) B\sum_{j=3}^L3^j
 <6(\lambda-2) B\,3^L$.
The recursion for $2^je_j$ has the same two coefficients as the rule
for $w_j$ with $m=j+2$, and one extra term
$-2^jh_{j+3}/(n-j-2)$. Starting from zeros and bounding each new
maximum by the preceding maximum plus the absolute extra term gives
\[
 \max_{j\ge1}2^j|e_j|\le\frac{\sum_i2^i|h_i|}{8(n-L)}
 <\frac{27}{8}\,48^L<\frac{2^M}{98}.
\]
Here $\lambda-2<n-L$ and the last inequality holds at $L=6$ and
improves as $L$ increases. Thus $0<2^jc_j<(99/98)2^M$ for $j\ge1$.
Also $z_0=(2n-7)w_1+4w_2>|e_0|$ by \eqref{bounds} and the formula
for $e_0$. This proves positivity. By \eqref{A} the coefficients of
$D_c$ through degree $L$ agree with the model, and its first three
coefficients are positive.

\smallskip\noindent\emph{The remaining differences.}
Put $d_{p,i}=[t^i](1-t)F_p/t$, extended by zero outside $[0,p]$.
Equations~\eqref{K} and~\eqref{A} give the first three entries
$p+1,2p-3,p-6$ and the following tail:
\[
\begin{array}{c|rrrr}
 &3\le i\le p-3&i=p-2&i=p-1&i=p\\ \hline
 p\ \text{even}&-4&-4&-5&-3\\
 p\ \text{odd}&-4&-5&-5&-2
\end{array}
\]
Thus a correction to the model can increase a coefficient only at
$i\ge p$, and by at most four.

For $L<j\le n/2$, let $X_s$ have the binomial distribution with $s$
trials and success probability $1/2$. By \eqref{model} the model
coefficient is $-(\lambda-2)2^{M+3}\Prob(X_{M+3}\le j)$.
The term $m=0$ needs no upward correction. For $m=M-h\ge1$ put
$x=j-\lambda$ and $\pi_h=\Prob(X_{M-h}\le x-h)$. Since $p=\lambda+h$,
the total upward correction is at most
\[
 4\sum_{h=0}^{M-1}2^{M-h}c_{M-h} \pi_h
 \le 4\cdot\frac{99}{98}\,2^M\sum_{h=0}^{M-1}\pi_h.
\]
If $x<0$ the sum vanishes. Otherwise, for $0\le h<M$ with $h\le x$,
\[
 \frac{M-h}{2}\pi_{h+1}
 =\mathbb E[X_{M-h}\ind_{\{X_{M-h}\le x-h\}}]\le (x-h)\pi_h .
\]
Hence $\pi_{h+1}\le(2x/M)\pi_h$ (also for $h>x$), and $2x\le M-\lambda$.
This gives $\sum \pi_h\le M\pi_0/\lambda$. Adding three trials shows
$\pi_0\le\Prob(X_{M+3}\le j)$, since $\lambda\ge3$.
The ratio of the upward correction to the magnitude of the model
coefficient is at most
\[
 \frac{99M}{196\lambda(\lambda-2)}
 \le\frac{99(6L+6)}{196(L+2)L}<\frac12 .
\]
The coefficient therefore remains negative. This argument also covers
arbitrarily large $d$ with $k$ fixed: when $\lambda>M$, we have
$j-\lambda<0$ throughout this range.

\newpage
For $n/2\le j\le n$ we show that every summand $q^m F_p$ has
nonpositive difference, where $p=n-m$. For $0\le i\le2$ and
$3\le r\le p-i$ we have
\[
 \binom m{j-i}\le\binom m{j-r},
\]
since $j-i\ge j-r$ and $2j-i-r\ge m$. This uses symmetry and
unimodality of the binomial coefficients, with zeros outside $[0,m]$.

In $\sum_i d_{p,i}\binom m{j-i}$, match the three positive amounts
$d_{p,2},d_{p,1},d_{p,0}$ in that order to the available negative
amounts $-d_{p,r}$ for $3\le r\le p-i$. These ranges are nested.
Through $p-2$ the total available is at least $4(p-4)\ge p-6$, and
through $p-1$ it is at least $4p-11\ge3p-9$. Through $p$ the two
totals agree by telescoping. Each matched pair contributes at most
zero by the binomial inequality. For $m=0$, $d_{n,j}$ itself is
strictly negative. Since $c_0>0$, this proves the last strict sign.
Clearing denominators of $c$ gives the required $g$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:height}]
Since $[t^0]C_z=0$, prescribing its first $L+1$ differences is equivalent
to prescribing its coefficients at ranks $1,\ldots,L+1$.
By Lemma~\ref{lem:integer}, choose signed integral vectors $s,w$ such that
\[
 [t^i](B_0+C_s)=h_i,\qquad [t^i]C_w=1\qquad(3\le i\le L+1).
\]
Let $g$ be as in Lemma~\ref{lem:flat}. The coefficients of $C_g$ at
these ranks have a common value $A>0$. Write $T=bA+r$ with $0\le r<A$
and take $z=s+bg+rw$. Then \eqref{linear} has the prescribed coefficients.
There are only finitely many remainders $r$. For each, all entries of
$z$ are nonnegative for large enough $b$, and the strict exterior signs
of $C_g$ dominate those of $B_0+C_s+rC_w$. A single threshold for $b$
therefore works for every remainder. This proves the assertion for
every sufficiently large $T$.
\end{proof}

\paragraph{Use of AI.}
OpenAI Codex developed the block construction and the initial proofs.
ChatGPT was used to revise the counting argument, derive the uniform
bounds in Theorem~\ref{th:valley}, and simplify the proof for general
$d$ in Theorem~\ref{th:height}. Both tools were used to write the text
and to check computations by exact arithmetic.

\end{document}